\documentclass[11pt]{article}

\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\hypersetup{pdftitle={Every orientation can be forced at the minimum Wiener index},
  pdfauthor={Obinna Okechukwu},pdfsubject={Extremal orientations of finite graphs},
  pdfkeywords={Wiener index, orientation, acyclic orientation, maximum cut}}
\DeclareMathOperator{\MaxCut}{MaxCut}
\DeclareMathOperator{\diam}{diam}
\title{Every orientation can be forced at the\\ minimum Wiener index}
\author{Obinna Okechukwu}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The Wiener index of an orientation is the sum of directed distances over
ordered pairs, with unreachable pairs contributing zero. Let $F$ be any
orientation of a graph $H$ with at least one edge, and let $b,k$ be
positive integers. We construct a $k$-connected graph of diameter two
and chromatic number $\chi(H)+1$ containing an induced copy of $H$.
Exactly two orientations minimize the Wiener index. They are reversals
of one another; one restricts to $F$ and preserves all its directed
distances. Every other orientation exceeds the minimum by at least $b$.
A directed even cycle thus disproves the conjecture of Knor, \v Skrekovski
and Tepeh that every graph has an acyclic minimizer, even for
three-colorable graphs. We also express the minimum for odd subdivisions
in terms of the maximum cut of the original graph. The decision problem
for the minimum is NP-complete even on three-colorable graphs of
arbitrarily large girth.
\end{abstract}



\section{Introduction}

Every orientation of a finite simple graph $G$ contributes one unit to
its Wiener index for each edge. A directed path of length two between
nonadjacent vertices adds two units for its ordered endpoints. A directed
cycle can produce many such pairs. Yet removing the cycle can cost more than it saves.

For an orientation $D$ of $G$, let $d_D(x,y)$ be the length of a shortest
directed path from $x$ to $y$, and put $d_D(x,y)=0$ if there is no such
path. In particular $d_D(x,x)=0$. Write
\[
 W(D)=\sum_{x,y\in V(G)}d_D(x,y),\qquad
 W_{\min}(G)=\min_{D\text{ orienting }G} W(D).
\]
Strong connectivity is not required. Plesn\'ik's NP-hardness result for
minimization under a strong connectivity constraint
\cite{Plesnik}, \cite[Section~4]{KST24} concerns a different problem. Here deleting the
last route from $x$ to $y$ decreases the contribution of $(x,y)$ to zero.

Knor, \v Skrekovski and Tepeh conjectured that some acyclic orientation
always attains $W_{\min}(G)$ \cite[Conjecture~11]{KST16};
see also \cite[Conjecture~4.3]{KST24}. There is a closely related
objective for which \emph{every} minimizer is acyclic. Let $\rho(D)$
count the ordered pairs of distinct vertices joined by a directed path.
Hakimi, Schmeichel and Young \cite[Theorem~3.1]{HSY} proved this assertion
for $\rho$. Indeed, one can orient a nontrivial strong component
acyclically without creating any new reachable pair, and at least one
previously reachable pair is lost.

The distinction lies in pairs that stay reachable. Reorienting the
component can lengthen their shortest paths. We construct a graph in
which every prescribed arc shortens the distances of many such pairs.
The unavoidable symmetry is reversal: reversing all arcs transposes the
distance matrix.

\begin{theorem}\label{thm:force}
Let $H$ be a finite simple graph with at least one edge and let $F$ be an
orientation of $H$. For all positive integers $b,k$ there is a
$k$-connected finite simple graph $G$ containing $H$ as an induced
subgraph, with
\[
                \diam(G)=2,\qquad \chi(G)=\chi(H)+1.
\]
Exactly two orientations of $G$ attain $W_{\min}(G)$. They are reversals
of one another. One of them, $D^*$, satisfies
\[
 D^*|_H=F,\qquad d_{D^*}(x,y)=d_F(x,y)\quad(x,y\in V(H)).
\]
Every orientation other than these two has Wiener index at least
$W_{\min}(G)+b$.
\end{theorem}

For a consistently oriented four-cycle, both minimizers contain a
directed cycle. The resulting separation from all acyclic orientations
holds already at chromatic number three (Corollary~\ref{cor:cycle}).
In contrast, orienting a bipartite graph from one part to the other
attains the edge count. A variant of the construction in
Section~\ref{sec:cycle} gives a counterexample on $18\,496$ vertices
without imposing the extra conditions on the host.

Two ingredients have distinct roles. We use nested neighborhoods, as in
Pomirleanu's constructions \cite{Path,Color}, to prescribe the directions
of all edges between layers. Within a single layer we leave the edges of
$H$ free. For each desired arc we supply many ordered pairs with a route
independent of $H$ and a shorter route through that arc. The number of
pairs with a shorter route grows quadratically in the size of the two
sets of endpoints. The number of other pairs whose distances can change
grows only linearly.

The complexity of computing $W_{\min}$ was posed as
Problem~4.2 of \cite{KST24}. Dankelmann
\cite[Theorem~3 and Section~4]{Dankelmann} proved NP-completeness for
the \emph{maximum} and discussed the minimum. For unrestricted graphs,
hardness of the minimum can already be deduced from the proof for
minimum reachability in \cite[Theorem~3.3]{HSY}; we explain the
deduction in Section~\ref{sec:cut}. Our reduction gives an exact formula.
Let $\MaxCut(H)$ be the largest number of edges going between two
parts of $V(H)$. If we replace each edge of $H$ by a path of odd length at
least three, the resulting graph $G$ satisfies
\[
 W_{\min}(G)=|E(G)|+2\bigl(|E(H)|-\MaxCut(H)\bigr).
\]
The proof in Section~\ref{sec:cut} gives NP-completeness even for
three-colorable graphs of any prescribed minimum girth.

\section{Forcing the order of the layers}\label{sec:layers}

We measure the part of the objective that can change. For an orientation
$D$ of $G$, put
\[
 J(D)=W(D)-|E(G)|
     =\sum_{\substack{x,y\in V(G)\\d_D(x,y)\ge 2}}d_D(x,y).
\]
For any collection of directed two-edge paths with nonadjacent ends,
each distinct ordered pair of endpoints contributes two to $J(D)$.
Different paths with the same ordered endpoints count just once.

Partition the vertices of a graph $B$ into nonempty layers
$V_1,\ldots,V_p$, in this order. An orientation is \emph{forward} if
each edge between different layers points to the later layer. Edges
within one layer may have either direction.

For an integer $N\ge 2$, add disjoint independent sets
$S_1,\ldots,S_p,T$, each of order $N$. Join every vertex of
$S=\bigcup_{i=1}^p S_i$ to every vertex of $T$. In $B$, the neighbors
of each member of $S_i$ are exactly
\[
                     V_i\cup V_{i+1}\cup\cdots\cup V_p .
\]
These are all the new edges. Denote the enlarged graph by $G$.
The suffix neighborhoods in this construction occur in the proofs of
\cite[Theorem~1]{Path} and \cite[Theorem~1]{Color}. The full bipartite
graph between $S$ and $T$ lets us impose one bound on the excess,
independently of the orientations allowed inside the layers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,box/.style={draw,minimum height=8mm,minimum width=13mm},
  every node/.style={font=\small}]
\node[box] (T) at (0,0) {$T$};
\node[box] (S) at (3.0,0) {$S_i$};
\node[box,minimum width=32mm] (V) at (7,-.78) {$V_i,\ldots,V_p$};
\node[box,minimum width=32mm] (U) at (7,.78) {$V_1,\ldots,V_{i-1}$};
\draw[->] (S) -- (T);
\draw[->] (S) -- (V.west);
\draw[dotted] (S) -- node[above,sloped]{nonedges} (U.west);
\draw[->] (V.north) -- (U.south) node[midway,right=3mm]{a backward arc};
\end{tikzpicture}
\caption{The arrows out of $S_i$ represent complete joins. A backward
arc from $V_i$ to an earlier layer gives $N$ two-edge paths with distinct
initial vertices and the same last vertex.}
\label{fig:layers}
\end{figure}

\begin{lemma}\label{lem:layers}
Extend a forward orientation of $B$ by directing every new edge out of
$S$. This extension preserves the excess. Conversely, every orientation
of $G$ with excess less than $2(N-1)$ is such an extension or its
reversal. Both assertions still hold if $p\ge2$ and $S_1$ is omitted.
\end{lemma}

\begin{proof}
In the stated extension, a path beginning at a vertex of $S_i$ reaches
only vertices of $T$ and vertices in the suffix beginning with $V_i$.
All are out-neighbors of its initial vertex. No directed path starting
in $B$ can leave $B$, and the vertices of $T$ are sinks. Thus no new
ordered pair contributes to the excess, and none of the old distances
changes.

Conversely, suppose that $J<2(N-1)$. Consider only the complete bipartite
graph on $S$ and $T$. If a vertex has $a$ incoming edges and $c$ outgoing
edges there, with $a,c\ge1$, then there are
\[
                     ac\ge a+c-1\ge N-1
\]
distinct ordered pairs of its neighbors at distance two. Those neighbors
lie in the same independent set, so these pairs contradict the bound on
$J$. Every vertex is therefore a source or a sink in this bipartite
graph. Since it is connected, all its edges have the same direction
between the two parts. After reversal if necessary, this direction is
from $S$ to $T$.

An arc from $B$ to a member of $S$ would give its tail a directed path
of length two to each of the $N$ vertices of $T$, none adjacent to it.
Hence all new edges point out of $S$. Finally, if an arc goes from
$V_i$ to $V_j$ with $j<i$, all $N$ vertices of $S_i$ reach its head in
two steps and are nonadjacent to it (Figure~\ref{fig:layers}).
This excludes every backward arc. Only the sets $S_i$ with $i\ge2$
were needed in the last argument, and omitting $S_1$ leaves at least
$N$ vertices in $S$ when $p\ge2$.
\end{proof}

\section{Making each prescribed arc a shortcut}\label{sec:short}

Let $m=|E(H)|$ and $q=\chi(H)$. Fix a proper coloring of $H$ with colors
$1,\ldots,q$. The assumption that $H$ has an edge gives $q\ge2$.
We construct a layered graph $B$ depending on a positive integer $M$.
Only the layer containing $H$ will have internal edges.

\subsection{The routes}

An arc $e=(u,v)$ should make it cheaper to get from a set $L_e$ to a set
$R_e$. If the only route passed through $H$, then making $v$ unreachable
from $u$ would reduce the cost to zero. We therefore provide a second
route of fixed length. We also join $L_e$ directly to the other right
sets: otherwise changing a single arc of $H$ might improve many of
those distances at the same time.

For each arc $e=(u,v)$ of $F$ add two independent sets $L_e,R_e$ of
order $M$, all disjoint from one another and from $H$. Color all left
vertices $1$ and all right vertices $2$. For $e\ne f$ join $L_e$
completely to $R_f$. Put no edges between $L_e$ and $R_e$.

Connect $L_e$ to $u$ by the following rule. If $u$ does not have color
$1$, join every left vertex of $L_e$ directly to $u$, and set $a_e=1$.
If $u$ has color $1$, use one new vertex of color $2$ adjacent to $u$
and to all of $L_e$, and set $a_e=2$. This vertex belongs only to the
left connection for $e$. On the right, set $b_e=1$ and join $v$
directly to all of $R_e$ if $v$ does not have color $2$. Otherwise set
$b_e=2$ and use a new common neighbor of $v$ and $R_e$ of color $1$.
In each case a connection has length two precisely when the direct
edges would join vertices of the same color.

Add a path on six new vertices $z_1,\ldots,z_6$, colored alternately
$2,1$, starting with $2$. Join $z_1$ to every left vertex and $z_6$ to
every right vertex. Thus the common route has length seven; it has the
parity needed for the two colors and is longer than every prescribed
route of length $a_e+1+b_e\le5$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small},
 group/.style={draw,minimum width=12mm,minimum height=10mm},
 point/.style={circle,fill,inner sep=1.6pt}]
\node[group] (L) at (0,0) {$L_e$};
\node[group] (R) at (10.5,0) {$R_e$};
\node[point,label=above:$u$] (u) at (3.8,.85) {};
\node[point,label=above:$v$] (v) at (6.7,.85) {};
\draw[->] (L.east) -- node[sloped,above]{$a_e$ steps} (u);
\draw[->,thick] (u) -- node[above]{$e$} (v);
\draw[->] (v) -- node[sloped,above]{$b_e$ steps} (R.west);
\foreach \j in {1,...,6}
  \node[point,label=below:{$z_{\j}$}] (z\j) at ({.7+1.3*\j},-.85) {};
\draw[->] (L.east) -- (z1);
\foreach \j [evaluate=\j as \k using int(\j+1)] in {1,...,5}
  \draw[->] (z\j) -- (z\k);
\draw[->] (z6) -- (R.west);
\end{tikzpicture}
\caption{Routes between a matched pair of sets. The upper arms denote
paths of the indicated lengths. The lower route is present regardless
of the orientation of $H$.}
\label{fig:routes}
\end{figure}

Place all left vertices in the first layer. Next come the six vertices
of the common path in their order, then all private left intermediates,
then $H$, then all private right intermediates, and then the right sets
together. Give each intermediate vertex and each $z_j$ its own layer.
Finally add a last layer consisting of two nonadjacent vertices of
colors $1$ and $2$. Join each to every earlier vertex of a different
color. These last vertices are sinks in every forward orientation.
Their purpose is to give common neighbors when we impose diameter two.

This completes $B$; there are no other edges. The coloring is proper,
and the induced copy of $H$ gives $\chi(B)=q$. Every orientation $D$
of $H$ determines exactly one forward orientation of $B$, denoted
by $\widehat D$.

\subsection{Comparison of forward orientations}

For the purpose of comparing routes, let $\delta_D(u,v)$ be the directed
distance in $D$ when $v$ is reachable from $u$, and let it be $+\infty$
otherwise. The value $+\infty$ excludes an unavailable route from a minimum;
the convention defining $W$ remains unchanged.

\begin{lemma}\label{lem:routes}
For each $e=(u,v)$, every pair $(x,y)\in L_e\times R_e$ satisfies
\begin{equation}\label{eq:routes}
 d_{\widehat D}(x,y)=\min\{7,\ a_e+\delta_D(u,v)+b_e\}.
\end{equation}
All other distances between vertices in the left and right sets are
independent of $D$.
\end{lemma}

\begin{proof}
Consider the first step out of $x$. A path entering $R_f$ for $f\ne e$
can continue only to a final sink, and a path entering a sink must stop.
A path using $z_1$ must follow the chain to $z_6$ to reach $y$, taking
seven steps in all. The only remaining possibility is to enter $H$ at
$u$. To reach $R_e$ the path must leave $H$ at $v$, since no exit from
$H$ leads to the common chain, and a private right intermediate can
lead only to its own right set or a sink. This gives
\eqref{eq:routes}.

The unmatched left-to-right pairs are arcs. No left vertex can be
reached from any other vertex of $B$, and a right vertex cannot reach
any other left or right vertex. The remaining distances in question
are therefore zero.
\end{proof}

Let $r$ be the number of vertices of $B$ outside the left and right
sets. In particular, $r$ is independent of $M$. For an orientation $D$
of $H$, let $\nu(D)$ be the number of edges whose directions in $D$ and
$F$ differ.

\begin{lemma}\label{lem:gap}
For every orientation $D$ of $H$,
\begin{equation}\label{eq:gap}
 J(\widehat D)-J(\widehat F)
 \ \ge\ \underbrace{\nu(D)M^2}_{\text{matched pairs}}
      \ -\ \underbrace{(4mMr+r^2)(r+1)}_{\text{pairs meeting the other vertices}} .
\end{equation}
\end{lemma}

\begin{proof}
For each arc $e=(u,v)$ of $F$ the least possible value in
\eqref{eq:routes} is $a_e+1+b_e$. It is attained precisely when
$u\to v$ is present: otherwise $\delta_D(u,v)\ge2$ and $7>a_e+1+b_e$.
Each disagreement thus increases $M^2$ distances by at least one. The
remaining distances among the $2mM$ left and right vertices do not change.

There are $(2mM+r)^2-(2mM)^2=4mMr+r^2$ other ordered pairs. A directed
path has at most one left vertex and at most one right vertex. A shortest
path can be taken simple, so its length is at most $r+1$. A contribution
can therefore decrease by at most $r+1$, even if reachability is lost.
Subtracting the constant edge count does not affect the comparison.
\end{proof}

\section{Proof of Theorem~\ref{thm:force}}

\begin{proof}
Choose $M$ and then $N$ so that
\begin{align*}
 M^2 &> (4mMr+r^2)(r+1)+b,\\
 N &\ge \max\{2,k\}, \qquad
 2(N-1)> |V(B)|^3+b .
\end{align*}
Such an $M$ exists since $r$ is fixed. Form $G$ using all the sets of
Lemma~\ref{lem:layers}, and take $D^*$ to be the extension of
$\widehat F$ in that lemma.

\emph{Minimum and distances.}
The excess of $D^*$ equals $J(\widehat F)<|V(B)|^3$, since all positive
distances in $B$ are less than $|V(B)|$. Every orientation with excess
at least $2(N-1)$ therefore costs more than $W(D^*)+b$. All others are
extensions of forward orientations or their reversals. By
Lemma~\ref{lem:gap}, among the extensions every alternative to $D^*$ costs more
than $W(D^*)+b$. Reversal preserves $W$, and the two orientations are distinct
since there is an edge. No path from $H$ can enter $S$ or $T$, and a
path that leaves its layer in $B$ cannot return. This proves the
distance assertion, including preservation of unreachability.

\emph{Coloring.}
Use color $1$ on $T$ and a new color on $S$. This gives $q+1$ colors.
A single vertex of $S_1$ sees all of $B$, which needs $q$ colors, so
fewer do not suffice.

\emph{Diameter.}
Every pair of distinct vertices of $B\cup T$ has a common neighbor in
$S_1$, and every pair in $S$ has one in $T$. Edges join $S$ to $T$.
If a vertex of $S_i$ is not adjacent to a vertex of $B$, the latter
lies in an earlier layer and is adjacent to at least one final sink.
Both sinks are adjacent to all of $S_i$. Thus the diameter is at most
two, and two distinct vertices of $T$ show equality.

\emph{Connectivity.}
Deletion of fewer than $k$ vertices leaves a vertex in each of $S_1$
and $T$. These two are adjacent, and every surviving vertex is adjacent
to at least one of them or is one of them. The order of $G$ exceeds
$k$, so $G$ is $k$-connected.
\end{proof}

\section{Directed cycles in every minimum orientation}\label{sec:cycle}

\begin{corollary}\label{cor:cycle}
For all positive integers $b,k$ there is a three-colorable
$k$-connected graph $G$ of diameter two in which every acyclic
orientation $D$ satisfies $W(D)\ge W_{\min}(G)+b$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:force} to a consistently directed even cycle of
length at least four. The cycle is bipartite, and both its prescribed
orientation and the reversal are cyclic.
\end{proof}

\begin{remark}
Taking the cycle longer than any prescribed path gives a directed path
of that length in every minimizer. Orienting edges from higher to lower
colors always gives an acyclic orientation, regardless of the number of
colors. These consequences are the two conjectures of Fang and Gao
\cite{FangGao} recorded in \cite[Conjectures~4.6 and~4.7]{KST24},
proved by Pomirleanu \cite[Theorem~1]{Path}, \cite[Theorem~1]{Color}.
Forcing a long path does not itself rule out an acyclic minimizer.
\end{remark}

\subsection{An explicit four-cycle example}

For the acyclicity question alone we can dispense with the coloring
and the diameter condition. Take $H=C_4$, prescribe clockwise arcs,
and use the following smaller base graph. Give each $L_e$ and $R_e$
eight vertices. Use the complete joins from $L_e$ to $R_f$ for $e\ne f$
and make all connections to $H$ direct. Use eight vertices
$z_1,\ldots,z_8$ instead of six on the common chain, giving a route
of length nine. There are no private vertices or final sinks. The
layers are the left sets together, then $z_1,\ldots,z_8$ in successive
layers with $H$ in the layer of $z_4$, then the right sets together.
There is no edge between $H$ and $z_4$.

Here is an exact count for the forward orientations. Write $\sigma$ for
the four bits in cyclic order specifying which edges of $D$ point
clockwise, and $\Phi$ for the sum over the four arcs of the distances
between one matched pair of endpoints per arc. A clockwise edge costs
three. For a reversed edge the cost is nine unless the other three
edges are all reversed, when the detour through $H$ costs five. For
this graph,
\begin{equation}\label{eq:small}
 J(\widehat D)=77+280M+W(D)-4+2M\bigl(W(D)+\rho(D)\bigr)+M^2\Phi,
 \qquad M=8.
\end{equation}
Indeed, the internal chain contributes $\sum_{j=2}^7(8-j)j=77$, and
pairs from the left sets to the chain or from the chain to the right
sets contribute $8M\sum_{j=2}^8j=280M$. Each vertex of $H$ has one
left set entering it and one right set leaving it. Each reachable ordered
pair of distinct vertices of $H$ thus contributes its distance plus one
for each of $2M$ pairs with exactly one endpoint in $H$.

Up to rotation the possibilities are as follows. The columns marked $1,2,3$
count pairs at the corresponding distances in $D$.
In the two consistently directed cases there are four pairs of each
length; in the row $0011$ two directed paths of length two have
the same ordered ends and count only once. In rows $0111$ and $0001$ the three-edge path has a direct arc between its ends
in the same direction.
\[
\begin{array}{c@{\quad}rrr@{\quad}r@{\quad}r}
\toprule
\sigma &1&2&3&\Phi& J(\widehat D)\\
\midrule
1111&4&4&4&12&3681\\
0111&4&2&0&18&3697\\
0011&4&1&0&24&4031\\
0101&4&0&0&24&3981\\
0001&4&2&0&30&4465\\
0000&4&4&4&20&4193\\
\bottomrule
\end{array}
\]
Take $N=1842$ and omit $S_1$. Since $2(N-1)=3682>3681$,
Lemma~\ref{lem:layers} reduces every possible minimizer to the table,
up to reversal. The unique minimum row forces a directed cycle.
There are ten layers, hence nine suffix sets and $T$. The order is
$4+8M+8+10N=18\,496$.

\section{Odd subdivisions and maximum cuts}\label{sec:cut}

The two costs $W$ and $\rho$ satisfy
\[
            W(D)\ge 2\rho(D)-|E(G)|,
\]
with equality precisely when no finite directed distance exceeds two.
Indeed, exactly $|E(G)|$ ordered pairs have distance one. This
observation explains the connection with the reduction of
Hakimi, Schmeichel and Young \cite[proof of Theorem~3.3]{HSY}.
Let $a_0$ count clauses in a not-all-equal 3-SAT instance and $e_0$
count edges in their graph. They obtain minimum reachability
$e_0+a_0$ in the satisfiable case and strictly more otherwise. In their satisfying orientation the
vertices of the six-cycles are sources or sinks, and on each clause
nine-cycle just one of the three intervening degree-two vertices is
mixed, with one edge in and one out. Both neighbors of that vertex are pure sources or sinks. Hence
there is no directed path of length three: its two internal vertices
would be adjacent mixed vertices. Their yes instance therefore has
minimum Wiener index $e_0+2a_0$, and the inequality excludes this value
in the no case.

Odd subdivisions give a different reduction, in which we can read off
the optimum from the number of edges left outside a maximum cut. A
source and a sink at opposite ends of an odd path permit alternating
directions throughout. Two sources, or two sinks, force a pair of
consecutive edges to point the same way along the path, as in
Figure~\ref{fig:signs}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
   pt/.style={circle,fill,inner sep=1.6pt}]
\foreach \row in {0,1}{
  \foreach \i in {0,...,5} \node[pt] (a\row\i) at ({1.4*\i},\row) {};
  \node[left=2mm] at (a\row0) {source};
}
\node[right=2mm] at (a15) {sink};
\node[right=2mm] at (a05) {source};
\foreach \i/\j in {0/1,2/3,4/5} \draw[->] (a1\i)--(a1\j);
\foreach \i/\j in {2/1,4/3} \draw[->] (a1\i)--(a1\j);
\draw[->,thick] (a00)--(a01);
\draw[->,thick] (a01)--(a02);
\foreach \i/\j in {3/2,3/4,5/4} \draw[->] (a0\i)--(a0\j);
\draw (a01) circle (3.4pt);
\end{tikzpicture}
\caption{Two orientations of a five-edge path. In the lower row the
circled vertex is the unique internal vertex with one edge in and one
out. Reversing every arc gives the other two endpoint choices.}
\label{fig:signs}
\end{figure}

\begin{theorem}\label{thm:cut}
Let $H$ be a finite simple graph with $m$ edges. Replace each edge $e$
by a path of odd length $s_e\ge3$, using new internal vertices distinct
for all paths. For the resulting graph $G$,
\[
 W_{\min}(G)=\sum_{e\in E(H)}s_e+2\bigl(m-\MaxCut(H)\bigr).
\]
In particular, if every length is $s$, the first term is $sm$.
\end{theorem}

\begin{proof}
First take any orientation $D$ of $G$. Label a vertex a source when
its outdegree is larger than its indegree, and a sink in the opposite
case, breaking ties arbitrarily. Call an incidence wrong if it enters
a vertex labeled a source or leaves one labeled a sink. An edge whose
ends have equal labels has exactly one wrong incidence, so the number
of such edges is at most
\[
 \sum_{v\in V(G)}\min\{d_D^+(v),d_D^-(v)\}
 \ \le\ \sum_{v\in V(G)}d_D^+(v)d_D^-(v).
\]
Here $d_D^+,d_D^-$ denote outdegree and indegree. The inequality holds
for nonnegative integers, including when one vanishes. The right side
counts directed paths of length two. Every cycle of $G$ uses entire
replacement paths and projects to a cycle of $H$, so it has length at
least nine. The ends of each two-edge path are therefore nonadjacent,
and two such directed paths with the same ordered ends would make a
four-cycle. Each therefore contributes two to $J(D)$.

Restricting the labels to $V(H)$ gives a cut. For at least
$m-\MaxCut(H)$ original edges the two ends have equal labels. Since
their replacement paths have odd length, each contains an edge with
equal labels at its ends. These paths are edge-disjoint, which proves
the lower bound.

For equality, label the two parts of a maximum cut of $H$ as sources
and sinks. Traverse each replacement path from one chosen end to the
other and write a plus for an edge pointing along this traversal, a
minus for one pointing against it. Start with a plus for a source
and a minus for a sink. For unlike labels alternate signs throughout.
For like labels repeat the first sign once, then alternate until the
end. Odd length makes the last sign equal to the first in the former
case and opposite in the latter, as required.

All original vertices are now genuine sources or sinks. A directed
two-edge path occurs exactly at a repeated sign, once on each path
representing an edge outside the cut. No such path extends to length
three since no sign occurs three times consecutively and no directed
path crosses an original vertex internally. The excess is exactly
$2(m-\MaxCut(H))$.
\end{proof}

\begin{corollary}\label{cor:np}
For every fixed integer $g\ge3$, deciding whether $W_{\min}(G)\le t$
is NP-complete even for three-colorable graphs of girth at least $g$.
\end{corollary}

\begin{proof}
A certificate consists of an orientation; breadth-first search from
each vertex gives the sum in polynomial time. If membership in the
restricted graph class is required, a proper three-coloring can also be
supplied and the girth bound checked in polynomial time.

The simple unweighted Max Cut problem is NP-complete
\cite[Theorems~1.1 and~1.2]{GJS}. Given a simple graph $H$ with $m$
edges and target cut size $K$, choose a fixed odd $s\ge3$ with
$3s\ge g$. Replace each edge by an $s$-edge path and set
$t=sm+2(m-K)$. Theorem~\ref{thm:cut} gives $W_{\min}(G)\le t$
exactly when $\MaxCut(H)\ge K$. The construction is polynomial since
$s$ depends only on $g$. Cycles have length at least $3s$, and a proper
coloring uses one color for all original vertices and alternates two
other colors along the internal vertices of each replacement path.
\end{proof}

\section{Open problems}

What is the least order of a graph with no acyclic minimizer? The
example in Section~\ref{sec:cycle} gives an upper bound, but most of
its vertices are used only to prescribe directions between layers.

For which natural classes of graphs does an acyclic minimizer always
exist? Besides bipartite graphs, the positive cases include graphs with
at most one cycle, the Petersen graph and prisms
\cite[Theorems~14 and~15]{KST16}, \cite[Section~4]{KST24}.

What approximation ratio for $W_{\min}(G)$ can be achieved in
polynomial time? In Theorem~\ref{thm:cut} increasing the subdivision
length increases the fixed term without increasing the cut-dependent
term.

\end{document}